\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,microtype}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Crowding in projections of real measurement arrays},pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{{\mathsf T}}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ep}{\varepsilon}
\newcommand{\smin}{\sigma_{\min}}
\newcommand{\av}{\operatorname{avg}}
\newcommand{\one}{\mathbf 1}
\newcommand{\M}{\mathcal M}
\newcommand{\Pj}{\mathbb{RP}^{k-1}}
\allowdisplaybreaks[2]
\title[Crowding in projections of real measurement arrays]{Crowding in projections of real measurement arrays}
\author{Nazeeh Abdul-Hadi}
\date{December 2026}
\begin{document}
\begin{abstract}
Consider a real Parseval array with $m$ columns and $2m-1$ rows.
Suppose every square row block has least singular value at least
$c/m^2$, with $c>0$ fixed. For any fixed $k\ge3$, project off $m-k$ rows chosen with
probability proportional to the reciprocal of their volume.
In probability the remaining lines can be covered by $o(m)$ balls
of radius $m^{-1/(k-1)}$. More generally, every positive fraction
of these lines must carry concentrations of reciprocal angular
distance. We prove moment estimates for counts in slabs and
transfer them to prescribed normals. A further consequence, by
sampling independently in a random slab, is a necessary condition
involving the distances of independent vectors to the spans of
the other samples. Within the sampled set, measure the distance
of each row, scaled by $\sqrt m$, to the span of the others. At each fixed
codimension at least two, the positive mass in any limiting
distance law is almost surely nonzero but has essential infimum zero.
The limiting reciprocal volumes, after normalization, form a
moment sequence whose representing measure has positive support
points arbitrarily close to zero.
We do not know whether arrays satisfying the singular value
hypothesis exist in unbounded dimensions.
\end{abstract}
\maketitle

\section{The restriction on projected directions}

For a real $n\times m$ array $A$ put
\[
 \omega(A)=\min_{|B|=m}\smin(A_B),
\]
where the subscript selects rows. We consider a sequence with
$m\to\infty$, satisfying
\begin{equation}\label{eq:hyp}
 n=2m-1,\qquad A^\T A=I,\qquad \omega(A)\ge c m^{-2}
\end{equation}
for some fixed $c>0$. In particular every $m$ rows are independent.
The Parseval assumption sets the scale. We explain the connection
with the maximum row norm below.

Write $X=\sqrt m A$ with rows $x_i^\T$. For a set $K$ with
$|K|=m-h$ let
\[
 E_K=\ker X_K,\qquad
 D_K=\sqrt{\det(X_K X_K^\T)},\qquad W_K=D_K^{-1}.
\]
Let $P_K$ be orthogonal projection onto $E_K$. Denote by $\PP_h$
the distribution on the sets $K$ with masses proportional to $W_K$.
Expectations under this law use the subscript $h$. These choices
of indices introduce no randomness into the design.

Fix $k\ge3$ and take $G$ of size $m-k$.
For $j\notin G$ let $p_j$ be the line of
$P_Gx_j$ in $E_G$, a point of $\Pj$. Use the metric $s(p,p')$ given by the sine of the smaller
angle, equivalently the norm of the difference of the orthogonal
projections onto the two lines. Put $s_{ij}=s(p_i,p_j)$.

\begin{theorem}\label{th:main}
Assume \eqref{eq:hyp}. For fixed $k\ge3$, fix $0<\eta<1$ and a nonnegative finite
function $b$ on $(0,1]$ with $b(t)\to\infty$ as $t\downarrow0$.
Then in $\PP_k$ probability
\[
 \min_{\substack{S\subseteq G^c\\ |S|\ge\eta m}}
 \frac1{m^2}\sum_{\substack{i,j\in S\\ i\ne j}}
                \frac{b(s_{ij})}{s_{ij}}\longrightarrow\infty .
\]
\end{theorem}

\begin{corollary}\label{cor:cover}
For every fixed $a>0$ the maximum size of a subset separated by
$a m^{-1/(k-1)}$ is $o(m)$ in $\PP_k$ probability. The same holds
for the number of balls of that radius needed to cover all the
lines.
\end{corollary}
\begin{proof}
In a separated subset, for $r\ge a m^{-1/(k-1)}$ each point has
at most $C_{a,k} m r^{k-1}$ neighbors within distance $r$, by
disjoint balls of half the separation and the volume bounds on
projective space. On dyadic annuli this gives a bounded normalized
sum with $b(t)=t^{-1/2}$. Apply Theorem~\ref{th:main}. A maximal
separated set gives a cover.
\end{proof}

The divergence occurs at the borderline of an energy estimate. If
the projected lengths are bounded above by a constant, the same sum
without $b$ on those indices has bounded expectation, as shown
below. The theorem also excludes an array sequence on which, with
probability bounded below, one can keep a positive fraction of the
lines with uniformly integrable reciprocal distances. Indeed one
can choose $b$ increasing to infinity sufficiently slowly on
successive intervals tending to zero, using a summable sequence of
bounds for the tails.

\subsection*{Phase retrieval}
Under a maximum row norm bound of one, the known deterministic
upper bound at this count is $O(m^{-2})$ \cite{IS}.
The lower Lipschitz constant of $x\mapsto|Ax|$, for Euclidean
data and distance modulo sign, is exactly $\omega(A)$. In each
coordinate the amplitude difference in absolute value equals
the smaller absolute evaluation on $x-y$ and $x+y$. At least $m$
coordinates use the same choice. Equality of the optimal constants
follows by taking $x-y$ a minimizing unit direction on a worst block
and $x+y$ a unit vector killed by its complement.
Balan and Wang \cite[Conjecture 5.1]{BW} ask for a universal
exponential upper bound. A restriction on sequences attaining the
inverse-square order leaves that question open.

For completeness, if the inverse-square order can be attained
under the row bound in unbounded dimensions, then it can be
attained in the form \eqref{eq:hyp}, possibly in smaller dimensions.
Here is the reduction used also in \cite{N}. For rows of norm at
most one put $R=(A^\T A+b_0 I)^{-1/2}$ with $b_0$ large.
Complete the rows of $AR$ to a Parseval family by taking repeated
small multiples of eigenvectors of $I-RA^\T A R=b_0 R^2$.
All squared lengths can be taken at most $1/b_0$. Fix $q=8$.
By the partition theorem of Marcus, Spielman and Srivastava
\cite[Corollary 1.5]{MSS}, the family splits into $q$ parts whose
outer product sums are at most $(q^{-1/2}+b_0^{-1/2})^2 I$.
Each sum thus dominates a positive constant times $I$ for large
$b_0$, by subtracting the other $q-1$ parts. Use the part with
fewest original indices $U$. Then $|U|\le m/4$ and
\[
 A^\T A\preceq C(A_U^\T A_U+b_0 I).
\]
Restrict to $\ker A_U$ and keep any $2(m-|U|)-1$ of the other
rows. The resulting operator has bounded norm. Its square blocks
inherit the lower bound by restoring $U$. Multiplication on the
right by the inverse square root of its column Gram matrix now
gives the assertion. The projections in the theorem concern the
resulting Parseval arrays.

\subsection*{Proof outline}
We use angular coordinates as in \cite{IS}, with all fixed moments
of a maximal function. The reciprocal volume weighting lets us
count rows close to a random hyperplane after projecting off
$m-h$ rows. An exclusion in three dimensions ensures that the
factorial moments up to order $h-2$ have the needed asymptotics.

If the main conclusion fails in dimension $k$, limiting measures
of sections yield $k-1$ sites in a thin slab, together with many
sites in a distant patch in a larger slab. Projecting off $k-3$
of the sites in the first group leaves two nearly parallel lines
in dimension three. They exclude the distant sites from a wider
slab than the count estimates permit. For this comparison we use
moving projections, as in the manuscript communicated by Speciel
\cite{Sp} and the interpolation argument of \cite{I}. We allow
singular positional laws. Removing additional rows from the defining
set of a normal produces regions of controlled volume and bounded
overlap. This permits a test in dimension $k$ to use a moment
of order $8k$ in dimension $8k+2$.

Finally we apply the factorial moment calculation to arbitrary
events on tuples. This turns a weighted deletion law into a mixture
of independent samples in total variation, with a consequence for
the effect of removing a single observation in Section~\ref{sec:sample}. Sections~\ref{sec:theta} and
\ref{sec:restoration} track the fraction of selected rows with
positive limiting distance to the other selected rows. If this
fraction had a positive lower bound, conditioning near its lower
endpoint would make the mass of nearly parallel pairs too small.
Section~\ref{sec:moment} then identifies a moment measure for
the limiting volume ratios.

\section{Angular estimates and reciprocal volumes}\label{sec:angles}

For $i\in K$ set $r_{K,i}=D_K/D_{K-i}$, the distance of $x_i$ from
the span of the other rows. Let $d_i^K\in E_K^\perp$ be the dual
to $x_i$ in that span, so $\norm{d_i^K}=r_{K,i}^{-1}$. We write
$K-i$ for deletion and $K+i$ for adjoining a new index. For
$|J|=m-1$ let $v_J$ be either unit normal. Use
\[
 u_j=m\langle x_j,v_J\rangle,\qquad
 b_{ji}=\langle x_j,d_i^J\rangle\qquad(j\notin J,\ i\in J),
\]
so $x_j=(u_j/m)v_J+\sum_{i\in J} b_{ji}x_i$. Define
\begin{equation}\label{eq:pressure}
 g_{J,i}=\frac1{m r_{J,i}}+\max_{j\notin J}\frac{|b_{ji}|}{|u_j|},
 \qquad L_J=\frac1{m-1}\sum_{i\in J}g_{J,i}^2 .
\end{equation}
In sums with $J$ fixed we drop its subscript. In the plane
$E_{J-i}$ let $\delta_i$ be the nearest angular distance of
the projected line $i$ to any other projected line. Resolving the
two coordinates of an exterior projection gives
\begin{equation}\label{eq:angle}
 g_i=\frac{1+\cot\delta_i}{m r_i}\asymp\frac1{m\delta_i r_i}.
\end{equation}

\begin{lemma}\label{le:angular}
For every $H$ of size $m-2$ and every fixed $p\ge1$,
\[
              \sum_{i\notin H}\delta_{H+i,i}
                              (1+L_{H+i}^p)\le C_p .
\]
\end{lemma}
\begin{proof}
The constants may depend on $c$ in \eqref{eq:hyp}. The inverse
of any square block of $X$ has norm at most $C m^{3/2}$. We first
record that the sum of squared dual lengths in any such block
$B$ is at most $2C^2m^3$. Indeed put
$D=Cm^{3/2}$ and $Q=X_B^{-\T}X_B^{-1}/D^2$, using
$X_B^{-\T}=(X_B^{-1})^\T$. Write an exterior row in the basis as
$a^\T$. The lower singular value bound before and after any
exchange gives
\[
        Q\preceq I,\qquad Q\preceq I-e_i e_i^\T+aa^\T
                      \quad (1\le i\le m)
\]
by testing a signal $X_B^{-1}z$. For projection $P$ onto $a^\perp$
this implies
$\langle Pe_i,QPe_i\rangle\le P_{ii}(1-P_{ii})$.
Summing and adding the bound one in the remaining direction gives
$\tr Q\le2-1/m$, since
$\sum P_{ii}^2\ge(m-1)^2/m$ by Cauchy--Schwarz.
The dual lengths for $J$ are no larger than those
in any extension, by orthogonal projection. Thus the first term
of $g_i$ contributes $O(1)$ to $L_J$.

For the second term, $-m b_{ji}/u_j$ is the coefficient on $i$
when expressing $v_J$ in the basis $J+j$. Fix $H$ and write the
exterior rows, with consistent signed copies, in the form
\[
 x_i/\norm{P_H x_i}=e(\theta_i)+X_H^\T f_i,\qquad
                         e(\theta)=(\cos\theta,\sin\theta)\in E_H.
\]
Continue the list by antipodes and interpolate the $f_i$ linearly
between consecutive angles. The linear map sending two distinct
unit directions to their respective $f_i,f_j$ has norm at most
$D$, since its negative gives the coefficients on $H$ of a planar
vector in the corresponding basis. In particular $\norm{f_i}\le D$
and $\norm{f'}\le D$ almost everywhere. For each $k\in H$ write
$w_k=|f_k'|$ for the absolute derivative of coordinate $k$ of the
interpolant. Let $\M$ denote the uncentered interval maximal
function on the circle of length $\pi$.
For $J=H+i$ the absolute coefficient on $k$ of $v_J$ in the
basis $J+j$ is
\[
 \left|\frac{(f_j)_k-\cos(\theta_j-\theta_i)(f_i)_k}
                  {\sin(\theta_j-\theta_i)}\right|
 \le |(f_i)_k|+C\M w_k(\theta)
\]
for every $\theta$ within $\delta_i/2$ of $\theta_i$. Take a signed
copy with angular difference of magnitude at most $\pi/2$, and
enlarge the intervening arc to contain $\theta$, at most doubling
its length. The coefficient on $i$ is bounded by $D$.
Consequently throughout that neighborhood,
\[
               L_{H+i}\le C\left(1+D^{-2}
                              \sum_{k\in H}(\M w_k)^2\right).
\]
The neighborhoods have disjoint interiors. The vector maximal
inequality of Fefferman and Stein \cite{FS} gives the assertion.

Here are details for the version needed. For nonnegative $u,w$,
$\int(\M w)^2 u\le C\int w^2\M u$.
Indeed the set $\{\M w>t\}$ is covered by triples of disjoint
intervals with average greater than $t$, by the interval covering
argument applied first to compact subsets. The integral of $u$
over each triple is bounded by three times the original length
times the infimum of $\M u$ there. At least half the required
integral of $w$ on the original interval comes from $\{w>t/2\}$.
This gives a bound $C t^{-1}\int_{w>t/2}w\M u$ for the weighted
level set. Integrate against $2t\dd t$. The same argument with
$u=1$ gives scalar strong bounds for every exponent greater than
one. Summing the weighted estimate over $k$ and using duality in
$L^p$ gives the required bound since $\sum_k w_k^2\le D^2$.
For $p=1$ use $u=1$ directly.
\end{proof}

Let $S_h$ be the average of $W_K$ over all sets of size $m-h$.
We will use the following counting rule. Let $K$ have law
$\PP_h$, and take a uniform ordered list $Y$ of $j<h$ distinct
exterior indices. Write $V_K(Y)$ for the volume of the projections
of their rows onto $E_K$. Reweight this experiment by
$1/V_K(Y)$. The mass is $S_{h-j}/S_h$. After normalization the
union $I=K\cup Y$ has law $\PP_{h-j}$ and $Y$ is a uniform
ordered list in $I$. This follows by cancellation since
$D_I=D_K V_K(Y)$. The reverse change of measure uses $V_K(Y)$.

\begin{lemma}\label{le:weights}
For every fixed $h\ge1$ and $p\ge1$,
\[
                 S_h\asymp_h S_1,\qquad \E_1 L_J^p\le C_p .
\]
\end{lemma}
\begin{proof}
For any $K$ at level $h$ one has
\[
         \sum_{j\notin K}\norm{P_K x_j}^2=mh
\]
by the column Gram matrix. Hence the mean squared length of a
new projection is bounded in terms of $h$ only. Jensen's
inequality and the counting rule give $S_h\le C_h S_{h-1}$ for
$h\ge2$, and by iteration
$\E_Y V_K(Y)^2\le C_h$ for every such $K$.

Average Lemma~\ref{le:angular} under $\PP_2$ and use the counting
rule to obtain
\[
  \frac{S_1}{S_2}\E_1\left[(1+L_J^p)
             \av_{i\in J} m\delta_i r_i\right]\le C_p .
\]
By \eqref{eq:angle} the average is bounded below by
$c'/\sqrt{L_J}$. Taking $p$ larger if necessary proves the moment
assertion and $S_1\le C S_2$.

The mean of $r_i$ for $J$ drawn under $\PP_1$ and $i$ uniform
in $J$ is $S_2/S_1\gtrsim1$. The mean of $r_i^3$ is bounded by
the same rule and the projected length identity. Thus with
probability bounded below, $J$ has a positive fraction of its
$r_i$ bounded below by a positive constant. Deleting $h-1$ uniform
indices has probability bounded below of using only these indices.
Their successive distances at deletion can only increase.
The volume of the deleted list after projection off the retained
rows is the product of these distances. Its expectation $S_h/S_1$
is therefore bounded below.
\end{proof}

For $G$ at level $k\ge3$ write $\ell_i=\norm{P_G x_i}$ for
$i\notin G$. In particular the two-index counting rule gives
\begin{equation}\label{eq:three}
       \E_k \frac1{m^2}\sum_{i\ne j,\ i,j\notin G}
                       \frac1{\ell_i\ell_j s_{ij}}\le C_k .
\end{equation}

\section{A small-scale exclusion}

\begin{lemma}\label{le:micro}
For $K$ of law $\PP_h$, $h\ge2$ fixed, and $i$ uniform in $K$,
\[
                m r_{K,i}\ \longrightarrow\ \infty
                         \quad\text{in probability}.
\]
\end{lemma}
\begin{proof}
First take $H$ at level two and extend by a uniform exterior
index $k$ to $J$. In the experiment with $J$ of law $\PP_1$
and $k,i$ uniform distinct indices in $J$, the change of measure
back to the first experiment uses density $(S_1/S_2)r_{J,k}$.
One can restrict to
\[
                 a\le r_{J,k}\le A,\qquad g_{J,i}\le B
\]
at arbitrarily small cost by taking $a>0$ small and $A,B$
large. This follows from the bounded third moment of $r_{J,k}$
and the bounded second moment of $g_{J,i}$ just proved.
If $m r_{H,i}\le C_1$, then
\[
   \frac1{mB}\le r_{J,i}\le C_1/m,\qquad
                     \delta_{J,i}\ge c_1(C_1,B)>0
\]
by \eqref{eq:angle}.

Put $G=J-\{i,k\}$. In its three-dimensional projection consider
the indices $k$ for which some line $i$ is angularly separated
from every other line by at least $c_1$ after projecting off $k$.
There are at most $C(c_1)$ choices of $i$ per such $k$. We claim
the expected fraction of these $k$ under $\PP_3$ tends to zero.

Indeed first restrict to $k$ of length $\ell_k\le A_0$, omitting
at most $3m/A_0^2$ indices. The directions from each such point
to the others in the projective plane omit an interval of fixed
angular size. One can take a subinterval of the gap adjacent to
the isolated direction. In affine coordinates on a fixed small
chart the same holds, with a smaller absolute size depending
on $c_1$. To justify this, take representatives $(1,p)$ for the
point at $p\in\R^2$. Projection perpendicular to $(1,p)$ takes
$(1,q)$ to the projection of $(0,q-p)$, a linear map on differences
whose condition number is bounded for $p$ in the chart. A finite
chart cover and a finite net of directions give a fixed fraction
of the points in one chart with a common omitted sector.
Projection onto the line perpendicular to its center is
bi-Lipschitz on that subset, also for the metric $s$.

For $b$ such points order their scalar coordinates in the bounded
chart. For each $1\le l\le b/2$ the sum of the $l$-step
distances is at most $C l$. The sum of their reciprocals is at
least $c b^2/l$ by Cauchy--Schwarz. The sum in \eqref{eq:three}
before normalization is therefore at least
$c(c_1)b^2\log b/A_0^2$ for $b\ge2$. It follows that for fixed
$A_0$ the fraction in question among the original $m+2$ sites,
counting only the retained points, goes to zero in probability
and in mean. Let $A_0$ grow. This proves the claim.

Return to the event under consideration. The change from $\PP_3$
and a uniform pair to $\PP_1$ and two uniform deletions has
density at most
\[
                 \frac{C}{\ell_k r_{J,i}}\le C m B/a
\]
on the restricted event, since $\ell_k\ge r_{J,k}$. The fraction
of qualifying ordered pairs has expectation $o(1/m)$ by the claim
and the bound on choices per $k$. This proves the lemma for
$h=2$.

For larger $h$, extend $K$ by $h-2$ uniform distinct rows to $H$.
The event for an old index implies the same event for $H$, and
a uniform index among the old indices is marginally uniform in
$H$ under uniform deletions. More precisely, under $\PP_2$
followed by uniform deletions the probability tends to zero.
The density for the original experiment is a bounded constant
times $V_K(Y)$, with bounded second moment under the deletion
experiment. The latter follows since its second moment is a
bounded constant times the first moment in the extension
experiment. Apply Cauchy--Schwarz.
\end{proof}

\begin{corollary}\label{cor:micro}
For $1\le j\le h-2$ fixed let $Z$ have the $j$ projected rows
from the counting rule, in orthonormal coordinates on $E_K$.
For every fixed $C_1>0$,
\[
        \E_{K,Y}\frac{\one_{\{\smin(Z)\le C_1/m\}}}{V_K(Y)}
                                      \longrightarrow 0 .
\]
Here $\smin$ for a short wide matrix means the least singular
value of its transpose.
\end{corollary}
\begin{proof}
A unit row combination of length at most $C_1/m$ has a coefficient
of magnitude at least $1/\sqrt j$. The corresponding distance at
level $h-j$ is at most $\sqrt j C_1/m$. Use the reweighted law,
Lemma~\ref{le:micro} and a union bound.
\end{proof}

\section{Counts near random hyperplanes}\label{sec:counts}

Given $F$ at level $h$ let $y$ be uniform on the unit sphere of
$E_F$. For weights $0\le a_j\le1$ fixed given $F$, write
\[
     N_t(y)=\sum_{j\notin F} a_j\one_{\{|m\langle x_j,y\rangle|\le t\}} .
\]

\begin{theorem}\label{th:counts}
For even $p\ge2$ and fixed $h\ge p+2$, uniformly in the choice
of weights and for fixed $1\le t\le R$,
\[
 \limsup_{m\to\infty}\E_{F,y}
      \left|\frac{N_t(y)}t-\frac{N_R(y)}R\right|^p
                                 \le C_{h,p}t^{-p/2},
                  \qquad F\sim\PP_h .
\]
\end{theorem}
\begin{proof}
For $j\le p$ distinct indices the conditional density of their
$m\langle x_i,y\rangle$ at $w\in\R^j$ is
\[
 \frac{c_{h,j}}{m^j V_F(Y)}
       \left(1-\norm{Z^\dagger w/m}^2\right)_+^{(h-j-2)/2},
 \qquad Z^\dagger=Z^\T(ZZ^\T)^{-1}.
\]
At exponent zero the last factor denotes the indicator of the
ellipsoid. This follows by slicing the sphere in the $j$ row
directions and changing variables. On a fixed box, in the sum
over all distinct lists and expectation over $F$, we may replace
the last factor by one with error tending to zero, even in
integrated absolute value. In fact the total mass of the
prefactors is bounded by Lemma~\ref{le:weights} and the counting
rule. Where $m\smin(Z)>C_1$ the replacement error relative to
the prefactor is uniformly small for large $C_1$. The other terms
are negligible by Corollary~\ref{cor:micro}.

Expand the $p$th power and group equal indices. Each occurrence
uses the difference of the two interval indicators divided by
their respective radii. Its integral vanishes. Thus any singleton
in the partition makes the term tend to zero. A block of
multiplicity $l\ge2$ costs at most $C_l t^{1-l}$ in the integral.
There are at most $p/2$ blocks in the remaining partitions,
which proves the result.
\end{proof}

\subsection*{A change of normal}
Let $J$ have law $\PP_1$, delete $q=h-1$ uniformly chosen distinct
indices $I$, and put $F=J\setminus I$. The following comparison
transfers a set of normal directions from this experiment to
Theorem~\ref{th:counts}. The order of the deletions can matter
for specifying an event.

\begin{lemma}\label{le:shift}
Fix $B_1,\ldots,B_q\ge1$. Suppose an event in the deletion
experiment requires $g_i\le B_i$ for each deleted index, writing
$B_i$ for the bound in its position in the list. For every such
choice take all directions
\[
 y=\frac{v_J+\sum_{i\in I} t_i d_i^J/m}
          {\norm{v_J+\sum_{i\in I} t_i d_i^J/m}},
 \qquad |t_i|\le c_h/B_i ,
\]
where $c_h>0$ is sufficiently small. For $j\notin J$ they satisfy
\begin{equation}\label{eq:move}
           \tfrac12 |u_j|\le |m\langle x_j,y\rangle|\le 2|u_j|.
\end{equation}
If all these directions give an event $\mathcal B(F,y)$, the
original probability is at most
\[
                    C_h\Big(\prod_i B_i\Big)\PP_{F,y}(\mathcal B)
\]
with the distribution of Theorem~\ref{th:counts}.
\end{lemma}
\begin{proof}
By \eqref{eq:pressure} the numerator before normalization changes
each exterior offset by at most $q c_h|u_j|$, and the denominator
lies between one and $1+q c_h$. This proves \eqref{eq:move}.
The volume of the $q$ dual vectors in the tangent plane is
$1/V_F(I)$ by duality to the projected rows. The area element
of $z\mapsto(v_J+z)/\norm{v_J+z}$ is
$(1+\norm z^2)^{-h/2}$ times Lebesgue measure on that plane.
The patch has normalized area at least
$c'_h m^{-q}/(V_F(I)\prod_i B_i)$.

For a fixed $F$, different sets $I$ have disjoint patches. To
see this suppose $I,I'$ give the same direction $y$. Project off
$F$ and the common indices. Let $M$ be the largest projected
length of a differing row multiplied by its own bound $B_i$ or
$B'_j$. Then $M\ge1/m$ by \eqref{eq:pressure}, since the projected
length dominates the distance in its own set. For $j\in I'\setminus I$
one has $|u_j|\le 2c_h/B'_j$ by \eqref{eq:move} and the datum in
the second patch. Express $x_j$ in $J$ and $v_J$ and apply the
projection. The absolute coefficient on $i\in I\setminus I'$ is
at most $B_i|u_j|$. Thus the weighted projected length of $j$ is
at most $2c_h(1/m+q M)$. The symmetric bound gives a contradiction
for small $c_h$. Counting possible orders costs at most $q!$.
For each $F$ the number of ordered lists is
$L=(m+1)\cdots(m+h-1)\ge m^q$. The deletion experiment assigns
the pair $(F,I)$ probability $\PP_h(F)S_h/(S_1 L V_F(I))$ by
the counting rule. Dividing by the area lower bound uses
$m^q/L\le1$. Summing proves the result.
\end{proof}

\section{Limits of sections}

We prove Theorem~\ref{th:main} by contradiction. Fix $k\ge3$ and
suppose along a subsequence an event $\mathcal A$ for $G$ has
$\PP_k$ probability at least $\rho>0$, and on this event a set
$S$ of at least $\eta m$ indices realizes a normalized sum at most
$C$. Choose one such set for each $G$ on the event.

Take $0<a<1<A_0$ and retain only $a\le\ell_j\le A_0$.
The upper cutoff drops few sites since $\sum\ell_j^2=km$.
The expected number with $\ell_j<a$ is $O_k(ma)$ by the one-index
counting rule. We may select these constants so that, reducing
$\mathcal A$ if necessary, its probability is at least $\rho/2$
and at least $3\eta m/4$ sites remain.

Fix $h=8k+2$. Choose $F$ by deleting $h-k$ uniform indices
from $G$ and, for every site $j\notin G$, form
\[
           Z_{G,j}=\E_{F\mid G}\norm{P_Fx_j}^2 .
\]
Their sum is at most $hm$. Keep only the sites with $Z_{G,j}\le C_0$
for sufficiently large fixed $C_0$. Thus the retained set
$S_0=S_0(G)$ has size at least $\eta m/2$. This choice precedes
the selection of any tuple.

In orthonormal coordinates on $E_G$ form a measure on
$K=[a,A_0]\times\Pj$,
\[
               \mu_m=\frac1m\sum_{j\in S_0}\delta_{(\ell_j,p_j)} .
\]
We consider its law under $\PP_k$ conditioned on $\mathcal A$.
The choice of coordinates can be arbitrary for each $G$.
The measures have mass between $\eta/2$ and two. By compactness
pass to a subsequence on which their laws converge weakly to
the law of a random measure $\mu$. Write $z=(\ell,p)$ for a site
in $K$ and use a unit representative $p$ in expressions invariant
under its sign. For a tuple of sites let $V$ denote the volume of
the rows $\ell p^\T$. Put $q=k-1$. By the assumed bound with $b$,
\begin{equation}\label{eq:UI}
 \lim_{\delta\downarrow0}\ \sup_{m,G\in\mathcal A}
 \frac1{m^2}\sum_{\substack{i\ne j\text{ in }S_0\\s_{ij}<\delta}}
                                      s_{ij}^{-1}=0 .
\end{equation}
For each $j\le q$, the tuple measures omitting repeated indices
converge in law to $\mu^{\otimes j}$ jointly with $\mu_m$, since
the omitted mass is $O_k(1/m)$. By lower semicontinuity and the
counting rule with Lemma~\ref{le:weights},
\begin{equation}\label{eq:finiteness}
              \E\int V^{-1}\dd\mu^{\otimes j}<\infty
                        \qquad (1\le j\le q).
\end{equation}
Only for pairs do we require uniform integrability before passage
to the limit.

Let $y$ be independent uniform on $S^{k-1}$ with probability measure
$\sigma$. For continuous $\varphi$ on $K$ use the count
\[
 M_t(\varphi)=\frac1{2t}\sum_{j\in S_0}
   \varphi(\ell_j,p_j)\one_{\{|m\langle x_j,y\rangle|\le t\}} .
\]
Write $M_t^{[q]}(B)$ for the sum over ordered distinct $q$-tuples
from $S_0$ with every indicated absolute offset at most $t$,
weighted by a continuous function $B$ of their sites and divided
by $(2t)^q$. In finite experiments expectations below use the
conditioned law of $G$.

\begin{lemma}\label{le:sections}
There are measurable finite positive measures $\lambda=\lambda_{\mu,y}$
on $K$ supported on $\langle p,y\rangle=0$, with
$\E\lambda(K)>0$ and $\E\lambda(K)^2<\infty$.
Almost surely $\lambda^{\otimes q}$ puts no mass on dependent
tuples. For each fixed $t>0$ and continuous function $f$ on
the compact space of measures under consideration times $S^{k-1}$,
\begin{align}
 \limsup_m \E|M_t(\varphi)-f(\mu_m,y)|^2
  &\le \E|\lambda(\varphi)-f(\mu,y)|^2+C/t
                   \quad (|\varphi|\le1),\label{eq:single}\\
 \lim_m \E f(\mu_m,y)M_t^{[q]}(B)
  &\ge \E f(\mu,y)\int B\,\dd\lambda^{\otimes q}
                              \label{eq:qmom}
\end{align}
where \eqref{eq:qmom} is for $f,B\ge0$ and $B$ supported on a
compact set of independent tuples.
\end{lemma}

\begin{proof}
For $s>0$ use the functions
\[
        K_s(z,y)=(2s)^{-1}\one_{\{\ell|\langle p,y\rangle|\le s\}}.
\]
For $j\le q$ independent sites and as the widths tend to zero
independently, the product of their kernels against $\sigma$
converges weakly to uniform probability on the perpendicular sphere
multiplied by $c_{k,j}/V$, with $c_{k,j}>0$ as in the spherical
density formula of Section~\ref{sec:counts}. For $j=q$ this is
uniform probability on two antipodes, with the same formula
for the multiplier. Indeed the density in the row directions
is proportional to $(1-\norm{x}^2)^{(k-j-2)/2}$ on the unit ball,
continuous near the origin, and the linear map to the evaluations
has absolute determinant $V$. The convergence against continuous
tests is uniform away from dependence on compact sets. For all
widths, the total mass is bounded by $C_k/V$. Integrate also over
radial factors from one to two, obtaining a bounded shell with
bounded density. The linear constraints now have at most twice
their original radii, and a change of variables in the row span
suffices.

For fixed continuous $\varphi$, the integrals of
$K_s(z,y)\varphi(z)$ against $\mu$ are Cauchy in $L^2$ of
$(\mu,y)$ by applying these bounds and \eqref{eq:finiteness} for
pairs to all three terms of the squared difference. A single
subsequence converges almost surely for a countable uniformly
dense family of tests including one. Boundedness of the masses
along the subsequence gives a weak limit $\lambda_{\mu,y}$,
representing the $L^2$ limits. The support assertion and positive
expectation follow from the one-site calculation.

The joint measure obtained by integrating against
$\lambda^{\otimes2}$ is given by first integrating over the
two sites against $\mu^{\otimes2}$, then over $y$ using the
perpendicular sphere measure with its multiplier. This follows
for products by $L^2$ convergence and for continuous tests by
uniform approximation. For $q$ sites the analogous formula gives
an upper bound on the joint measure for $\lambda^{\otimes q}$.
Indeed, take the almost surely converging subsequence above, use
Fatou's lemma for nonnegative continuous tests, and apply dominated
convergence in the kernel calculation using \eqref{eq:finiteness}.
This proves integrability of $\lambda(K)^q$ and absence of mass on
dependent tuples. In particular, wherever $\lambda\ne0$, its
direction marginal has no atoms and gives zero mass to each
proper linear subspace of $y^\perp$.

Apply the same kernel calculations to the empirical measures
with widths $t/m$. For distinct pairs first use a continuous
cutoff away from parallelism. Uniform convergence there and
weak convergence of laws apply. Remove the cutoff by
\eqref{eq:UI} and the kernel bound. This gives convergence of
first and off-diagonal second moments with continuous tests.
The diagonal term in $\E M_t(\varphi)^2$ is at most $C/t$.
Expanding the square gives \eqref{eq:single}. For
\eqref{eq:qmom} the test already cuts off dependence, so the
limit equals the perpendicular sphere formula that bounds the
right hand side.
\end{proof}

\section{Close pairs with distant neighbors}

In a $q$-tuple use the first $k-3$ sites as auxiliary sites and
call the final two the pair. Let $P$ be orthogonal projection off
the auxiliary directions, the identity when $k=3$. For the
projected pair let $s'$ denote the sine of the angle between them.
Use patches $U_1,\ldots,U_{k-3},U,V_0$ in projective space, with
disjoint closures and the property that one direction from each
closure always gives $q$ independent directions. Fix continuous
functions in $[0,1]$ supported respectively in these patches,
denoted by $\phi_1,\ldots,\phi_{k-3},\phi,\psi$. They can be
chosen so that for some $d>0$
\begin{equation}\label{eq:patch}
        \lambda(\phi_l)\ge d\ (1\le l\le k-3),\qquad
        \lambda(\phi)\ge d,\qquad \lambda(\psi)\ge4d
\end{equation}
with positive probability. Indeed Lemma~\ref{le:sections}
gives independent samples on a positive measure set, and one
may choose from countably many neighborhoods and bumps. By
compactness, for any choice of the auxiliary sites in their
patches the rows from $U,V_0$ retain lengths at least $c_0>0$
under $P$ and their projected directions have sine of angle
at least $c_0$ across the two patches.

For every sufficiently small $s>0$, choose a continuous
$0\le B_s\le1$ supported where the auxiliary sites belong
to their patches and both sites of the pair belong to $U$,
with $0<b_s\le s'\le s$, so that
\begin{equation}\label{eq:close}
 \E\,\one_{\{\lambda(\psi)\ge 4d\}}
                   \int B_s\,\dd\lambda^{\otimes q}\ge c_2 s .
\end{equation}
In fact, for fixed auxiliary sites in the section, projected
directions from $U$ lie on the projective circle of the
two-dimensional subspace $P(y^\perp)$. Partition it into
$O(1/s)$ arcs of diameter at most $s/2$. The sum of squares
of their $\phi$-weighted masses is at least $c d^2s$ on
\eqref{eq:patch}. Integrate over the auxiliary sites, using
their bump functions. Multiply this product of bumps on the tuple
by a continuous cutoff equal to one for $s'\le s/2$ and zero
for $s'\ge s$. A further cutoff near zero loses arbitrarily
little for fixed $s$ by the absence of mass on dependent tuples.
The functions extend by zero off the patches. No rate for $b_s$
is needed.

Set
\[
                 B=s^{-2/3},\qquad e=c_3/B
\]
with $c_3$ small depending only on $k,a,A_0$.
Put $Y_s=(2e)^q M_e^{[q]}(B_s)$. It is a weighted count of
ordered distinct indices $I$ from $S_0(G)$. Retain in $Y_s^*$
only the terms with $J=G\cup I$ satisfying
\begin{equation}\label{eq:good}
         g_{J,l}\le B\quad(l\in I),\qquad L_J\le s^{-1/32}.
\end{equation}

\begin{lemma}\label{le:mass}
For all sufficiently small fixed $s$,
\[
 \limsup_m \E (Y_s-Y_s^*)\le C e^q s^{4/3},
       \qquad 0\le Y_s^*\le q!
\]
for all sufficiently large $m$ in the pointwise assertion.
For every sufficiently large fixed $R$ depending on $s$,
\[
       \liminf_m \E\,Y_s^*\one_{\{M_R(\psi)\ge d\}}
                                               \ge c_4 e^q s .
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{le:sections}, the probability
of $q$ small offsets is at most $C e^q/(m^q V_G(I))$.
Summation and the counting rule reduce the first bound to
$C e^q$ times the probability of failure of \eqref{eq:good}
under $\PP_1$ and $q$ uniform deletions. Conditioning on
$\mathcal A$ costs only a constant. Use the second moments
of $g_{J,l}$ and the $64$th moment of $L_J$.

For a retained tuple, $y$ is within $O_s(e/m)$ of one of
the two unit normals $v_J$, since its sites range in a compact
set of independent tuples. Choose the sign accordingly. For
any exterior $j$, taking the inner product of its expansion in
$J,v_J$ with $my$ gives
\[
   m\langle x_j,y\rangle
      =u_j\langle v_J,y\rangle+
            \sum_{l\in I} b_{jl}\,m\langle x_l,y\rangle .
\]
Since $|b_{jl}|\le B|u_j|$, the absolute value is between
$|u_j|/2$ and $2|u_j|$. If another site of $S_0$ had absolute
offset at most $e$, its length after projecting off $G$ would
be at most $2e/m+2qBe A_0<a$ for large $m$. Thus the tuple
is unique up to order.

For continuous $0\le f\le1$ of the empirical measure and $y$,
\eqref{eq:qmom} gives
\[
       \lim_m \E f(\mu_m,y)Y_s
            \ge (2e)^q\,\E f(\mu,y)\int B_s\,\dd\lambda^{\otimes q}.
\]
Choose a continuous $D$ approximating $\lambda(\psi)$ in $L^2$,
and take $f$ zero for $D\le2d$, one for $D\ge3d$, with a linear
transition. The approximation may be as close as desired for
each fixed $s$. By integrability of $\lambda(K)^q$, we can make
the last expectation at least $c_2 s/2$ using \eqref{eq:close}.
Passing to $Y_s^*$ costs $O(e^q s^{4/3})$. On $f>0$ and
$M_R(\psi)<d$ we have $|M_R(\psi)-D|>d$. The remaining loss
is bounded in the limit superior by
\[
              q!d^{-2}\big(\E|\lambda(\psi)-D|^2+C/R\big)
\]
using the pointwise bound and Lemma~\ref{le:sections}.
Take the approximation accurate enough and then $R$ large
enough. This proves the stated inequality.
\end{proof}

For a tuple counted in the last assertion, at least $2dR$ sites
of $S_0$ have direction in $V_0$ and $|u_j|\le2R$. Write $i,l$
for the pair, and $v=r_{J,i}d_i^J$. This is a unit vector in the
three-dimensional complement of $G$ and the auxiliary rows,
perpendicular to the projection of $x_l$ there and to $v_J$.
Therefore these distant sites satisfy
\begin{equation}\label{eq:far}
                        |\langle x_j,v\rangle|\ge c_5>0
\end{equation}
for large $m$. Indeed their projected lengths and the sines of
their angles to the projection of $x_l$ are bounded below,
and $|\langle x_j,v_J\rangle|\le 2R/m$.
On the other hand $r_{J,i}\le A_0 s$ by the definition of $s'$.
For \emph{every} exterior index $j\notin J$,
\begin{equation}\label{eq:hole}
 |\langle x_j,v\rangle|=r_{J,i}|b_{ji}|
                         \le A_0 s^{1/3}|u_j| .
\end{equation}
Thus \eqref{eq:far} forces $|u_j|\ge c_5s^{-1/3}/A_0$.

Using again the probability upper bound
$C e^q/(m^q V_G(I))$ and the counting rule, we have proved
the following. In the experiment with $J$ of law $\PP_1$ and
$q$ uniform ordered deletions $I$, the probability of
\eqref{eq:good}, \eqref{eq:hole} and at least $2dR$ sites
in $S_0(G)$ satisfying \eqref{eq:far} and $|u_j|\le 2R$ is at
least $c_6 s$ for all large $m$. We include $G\in\mathcal A$
in this event. The constants $c_4,c_5,c_6$ can be chosen
independently of $s$ and $R$.

\section{Completion of the proof}

From $G$ delete an additional $h-k$ uniform indices to obtain
$F$. For each such index $l$ require $g_{J,l}\le s^{-1/32}$.
By \eqref{eq:good} and a union bound the probability of any
failure, conditionally on the first deletions and $J$, is
$O_h(s^{1/32})$. Of the distant sites just found, at least
$dR$ retain $\norm{P_F x_j}\le C_7$ with conditional probability
at least $3/4$, for $C_7$ sufficiently large. Indeed each
$Z_{G,j}$ is bounded by $C_0$. Apply Markov's inequality to
the fraction that violate the length bound. Thus the probability
that all requirements hold is at least $c_8s$.

Apply Lemma~\ref{le:shift} with bounds $s^{-2/3}$ on the first
$q$ indices and $s^{-1/32}$ on the remaining ones. To identify
an event for the resulting direction $y$, choose a net of unit
vectors in $E_F$ of mesh less than $c_5/(4C_7)$ and bounded
cardinality depending only on the fixed constants and $h$.
The net is fixed given $F$. Use the member $v'$ closest to $v$,
which belongs to $E_F$. Take weights
\[
       a_j=\one_{\{\norm{P_Fx_j}\le C_7,\,
                         |\langle x_j,v'\rangle|\ge c_5/2\}} .
\]
All the $dR$ retained distant sites have weight one.
Every exterior index of $J$ with weight one satisfies
$|\langle x_j,v\rangle|\ge c_5/4$, so by \eqref{eq:hole}
and \eqref{eq:move} its new absolute offset is at least
$c_5 s^{-1/3}/(8 A_0)$. Set $t=c_5 s^{-1/3}/(16A_0)$.
We take $s$ small and $R$ large so that
\[
      1\le t\le 4R,\qquad N_t(y)\le h-1,\qquad
              N_{4R}(y)\ge dR,\qquad (h-1)/t<d/8 .
\]
The upper bound allows all deleted indices. The two normalized
counts differ by at least $d/8$. By Theorem~\ref{th:counts}
with $p=8k$ and the union bound over the net, the limit superior
of the probability of this event is at most $C t^{-4k}$.
Consequently
\[
       c_8s\le C s^{-2(k-1)/3-(7k+2)/32}t^{-4k}
                            \le C' s^{(43k+58)/96}.
\]
The exponent is greater than one, a contradiction as
$s\downarrow0$. This proves Theorem~\ref{th:main}.
\section{Independent samples and the effect of a deletion}\label{sec:sample}

The sampling in Theorem~\ref{th:main} concerns subsets of a fixed
array. There is also a necessary condition involving genuinely
independent samples. No independence assumption on the array is
needed to obtain it.

\begin{proposition}\label{pr:tv}
Fix $p\ge1$, $d\ge2$ and set $h=p+d$. Choose $H$ at level $d$
and delete a uniform ordered list $Y$ of $p$ indices to obtain $F$.
Under \eqref{eq:hyp} the law of $(F,Y)$ differs by $o(1)$ in total
variation from a mixture of laws obtained by fixing $F$ and
sampling the $p$ indices independently and uniformly from a
subset of $F^c$. The minimum size of the subsets in the mixture
can be taken to tend to infinity. Moreover, for each fixed
$p,d$ the lengths $\norm{P_Fx_j}$ at the sampled indices are
bounded in probability.
\end{proposition}
\begin{proof}
First take $T$ large and fixed. Draw $F$ at level $h$ and a
uniform unit $y$ in $E_F$. Let $S$ be the indices outside $F$
with $|m\langle x_j,y\rangle|\le T$, and write $N=|S|$.
Give the outcome weight $(N/(2T))^p$. At positive weight draw
$p$ indices independently and uniformly in $S$.

Before normalizing, each ordered distinct list has weight
$(2T)^{-p}$ on the event that all its indices belong to $S$.
By the density calculation in Theorem~\ref{th:counts}, the
resulting measure on $F$ and the distinct lists differs in
total variation by $o(1)$ from the one giving each $(F,Y)$ mass
\[
                  \frac{\PP_h(F)c_{h,p}}{m^p V_F(Y)} .
\]
Indeed the integrated error was estimated in absolute value,
and the density calculation applies to odd $p$ as well.
This last measure, normalized, is exactly the desired deletion
law by the counting rule. Its total mass is bounded above and
below by positive constants, since the number of lists per $F$
is asymptotic to $m^p$ and $S_d/S_h\asymp1$.
The mass of repeated lists is $O_{p,d}(1/T)$ in the limit
superior, by grouping into $j<p$ distinct indices and using
the same bound with $j$ in place of $p$. The event $N<\sqrt T$
has weight at most $T^{-p/2}$. Discard it and normalize. Letting
$T$ increase sufficiently slowly with $m$ gives the approximation.

For the length assertion put $U=N/(2T)$, and let $U_b$ be the
corresponding normalized count restricted to
$\norm{P_F x_j}>b$. Before weighting,
\[
       \E U_b\le C_h/b,\qquad \E U^{p+1}\le C_h\qquad(T\ge1).
\]
The first bound follows by the one-site spherical density. The
second follows by grouping equal labels. Even at $p+1=h-1$
distinct labels we only need the upper bound from the shell
argument in Lemma~\ref{le:sections}, followed by the counting
rule. Since $U_b\le U$, the mass of the first draw with length
above $b$ before normalization is at most
\[
      \E U^{p-1}U_b\le
       (\E U^{p+1})^{(p-1)/p}(\E U_b)^{1/p}.
\]
For $p=1$ just use the first bound. The normalizing mass stays
bounded below, and the same estimate applies to each draw.
\end{proof}

Here is a consequence in which the distribution of samples may
vary with the number of draws. Given a list $z_1,\ldots,z_p$,
write $z_i'$ for the projection of $z_i$ perpendicular to
$\operatorname{span}(z_3,\ldots,z_p)$ for $i=1,2$.
Use $s$ for the sine metric of their lines when both are nonzero,
in any ambient dimension.

\begin{theorem}\label{th:sample}
If a sequence as in \eqref{eq:hyp} exists, there are constants
$0<a<A_0$ and $\alpha>0$ with the following property. For
every $p\ge3$ there is a finite $B_p$ such that for all $\ep>0$
and $L\ge p+2$ there exists a finite set of at least $L$ vectors
in $\R^{p+2}$ with lengths in $[a,B_p]$, every $p+2$ independent,
such that $p$ independent uniform draws have
probability at least $\alpha$ to be distinct and satisfy
\begin{equation}\label{eq:sample}
 \begin{split}
 a\le\norm{z_i'}\le A_0\quad(i=1,2),\qquad
      s(z_1',z_2')<\ep ,\\
 \operatorname{dist}\big(z_3,\operatorname{span}
                  \{z_i:1\le i\le p,\ i\ne3\}\big)\ge a .
 \end{split}
\end{equation}
\end{theorem}

The first two vectors would thus both have small distance to
the span of the others. Removing either would restore a distance
at least $a$ for the other. At the same time a third sample
has distance at least $a$ even before the removal.

\begin{proof}
Take $G$ at level four and restrict to the sites with
$a_0\le\ell_i\le A_0$ for some fixed $0<a_0<A_0$, choosing
the bounds so that with probability at least $1/2$ there are
at least $m/2$ such sites. This is possible by the length
identity and the counting rule. On $[0,1]$ take the expectation
under $\PP_4$ of the measure
\[
            \frac1{m^2}\sum_{i\ne j}
                 \frac{\delta_{s_{ij}}}{\ell_i\ell_j s_{ij}}
\]
over the retained sites, using point masses. Its total mass is
bounded by \eqref{eq:three}. Pass to a subsequence with weakly
convergent expected measures.

The limit must have an atom at zero. Otherwise the measures have
uniformly small tails there, since each individual measure gives
zero mass to zero. Choose a decreasing sequence of radii tending
to zero with tail bounds $2^{-l}$ at the $l$th radius. Taking
$b(t)$ to be one plus the number of radii greater than $t$ gives
a function diverging at zero with uniformly bounded integrals.
By the length bounds and Markov's inequality this contradicts
Theorem~\ref{th:main} on the event with at least $m/2$ sites.

The atom supplies a constant $\beta>0$ such that for every
fixed $\ep>0$ and all sufficiently large $m$ along this
subsequence the following event has probability at least $\beta$.
Take $H$ of law $\PP_2$ and two uniform distinct indices $i,j$
in it. In the projection off $G=H-\{i,j\}$, both sites have
lengths between $a_0$ and $A_0$ and $s_{ij}<\ep$.
Indeed the open interval $[0,\ep)$ in the relative topology
captures the atom in the limit inferior. The counting rule changes
the expected restricted mass to this probability up to a factor
bounded above and below, uniformly in $\ep$.

We give details of the extra distance condition. For $a>0$ let
$f_K$ be the fraction of indices $l\in K$ with $r_{K,l}\ge a$.
For every $0<\delta<1$,
\[
            \PP_2(f_H<\delta)
                  \le C\big(a+(\delta+1/(m-1))^{2/3}\big).
\]
Indeed obtain $H$ by deleting a uniform $l$ from $J$ of law
$\PP_1$, with density $(S_1/S_2)r_{J,l}$. If $f_H<\delta$ then
$f_J\le\delta+1/(m-1)$, since the retained distances can only
increase on deletion. In the mean of the density discard first
$r_{J,l}<a$ at cost $O(a)$, then use H\"older's inequality and
the bounded third moment from Lemma~\ref{le:weights}.

Choose $a\le a_0$ and $\delta$ small so this upper bound is
less than $\beta/2$ for large $m$. Given the first two labels,
a third uniform distinct label has chance at least $\delta/2$
to have $r_{H,l}\ge a$ on $f_H\ge\delta$. Thus the joint event
has probability at least $\beta\delta/4$. Delete $p$ uniform
ordered labels from $H$ with these three first, denoting the
result by $F$. The corresponding $p$ projections onto $E_F$
satisfy \eqref{eq:sample}. Indeed for each tested distance
projecting off the indicated rows in $E_F$ is the same as
projecting off them together with $F$ in the original space.

Apply Proposition~\ref{pr:tv} at $d=2$ with this $p$ fixed.
Choose $B_p\ge A_0$ so the length cutoff costs less than
$\beta\delta/16$ for all large $m$, independently of $\ep$.
Take $m$ sufficiently large also for the approximation error
to be less than $\beta\delta/16$ and all subsets in the mixture
to have size at least $L$. One component thus gives the event
including the upper cutoff with probability at least
$\alpha=\beta\delta/8$. The projected vectors in that component
have the required independence by full spark, since restoring
$F$ gives a square block. Rescale each vector outside the stated
length interval to the nearer endpoint. This preserves the
event just counted, since the first three vectors in it have
length at least $a$, and only the spans of the remaining
vectors matter.
\end{proof}

A uniform upper estimate for the probability of
\eqref{eq:sample} tending to zero as $p$ grows and $\ep$ is
taken sufficiently small depending on $p$ would therefore imply
$\omega=o(m^{-2})$ under the row bound. The estimate would need
to hold for every fixed $a,A_0$ and choice of the finite bounds
$B_p$. We do not establish it.

\begin{remark}\label{rem:scale}
An upper bound independent of $\ep$ on the input lengths matters.
Omit it and the sampling condition holds without any assumption
on measurement arrays. Indeed for fixed $p$ take independent
standard Gaussian vectors $v_i\in\R^{p-1}$, $w_i\in\R^3$ and put
\[
                  z_i=b_i(v_i,t w_i),\qquad t>0,
\]
where $b_i$ take values $1,t^{-1}$ independently and equiprobably,
independently of the vectors. Condition on $b_1=b_2=1$ and
$b_3=t^{-1}$. As $t\downarrow0$ the first two projected lengths
tend to independent absolute standard normals and the sine tends
to zero almost surely. Indeed the vectors $v_3,\ldots,v_p$
leave one orthogonal dimension. The span of the other vectors
than the third is the graph of $tD$ for a linear map $D$ with
$Dv_i=w_i$ for $i\ne3$. Thus the distance of the third is at
least
\[
             \frac{\norm{w_3-Dv_3}}{1+t\norm D}.
\]
Conditional on everything but $w_3$, the numerator exceeds
$1/2$ with probability bounded below by a positive absolute
constant, by one Gaussian coordinate. Taking $a=1/4$ and
$A_0=2$ gives a positive lower bound independent of $p$ for
sufficiently small $t$ depending on $p,\ep$. One gets finite
sets by drawing a large independent population, which is full
spark almost surely. Sampling $p$ distinct indices from it
reproduces the independent law on average, and uniform draws
have distinct indices with probability arbitrarily close to one.
Increasing the lengths below $a$ to $a$ again preserves the event.
\end{remark}

\section{Distances inside the sampled set}\label{sec:theta}

The earlier results concern the rows \emph{outside} the sampled
set. We now study the rows in the set itself. Recall that $r_{K,i}$
is the distance of $x_i$ to the span of the other rows in $K$,
with $X=\sqrt m A$. Write
\[
        f_a(K)=\frac{\#\{i\in K:r_{K,i}\ge a\}}{|K|}.
\]
A row giving a small distance can make other rows look close to
dependence as well. We will keep track of how many distances can
be restored by one deletion.

\begin{theorem}\label{th:theta}
Assume \eqref{eq:hyp} and fix $h\ge2$. In every subsequential
limit in distribution of the random probability measures
\[
           |K|^{-1}\sum_{i\in K}\delta_{r_{K,i}}
               \qquad(K\sim\PP_h)
\]
on $[0,\infty]$, the mass assigned to $(0,\infty]$ is strictly
positive almost surely and has essential infimum zero.
For every fixed $a>0$ and $0<\eta<1$ one has
\[
                 \liminf_{m\to\infty}\PP_h(f_a(K)<\eta)>0 .
\]
\end{theorem}

In particular the distances can be small for almost the entire
sampled set, with probability bounded away from zero for
each fixed cutoff. We do not claim a bound uniform in the cutoff
over different limiting laws. This conclusion is compatible with
Lemma~\ref{le:micro}, which rules out distances of order $1/m$ for
a typical individual index.

We use a limit formulation. For each fixed $h$ pass to a common
subsequence on which $S_h/S_1\to s_h\in(0,\infty)$ and the
random empirical measures
\[
                \lambda_K^r=|K|^{-1}\sum_{i\in K}\delta_{r_{K,i}},
                \qquad K\sim\PP_h ,
\]
converge in distribution on the compactified interval $[0,\infty]$.
Write $\Theta_K$ for the mass of $(0,\infty]$ in the limiting
measure and $\nu_h$ for its law. Labels such as $K$ on limiting
variables indicate the sampling experiment. We will show
\begin{equation}\label{eq:zeroedge}
       \nu_h(\{0\})=0,\qquad \nu_h((0,\eta))>0
                         \quad(h\ge2,\ \eta>0).
\end{equation}

\subsection*{Deletion experiments in the limit}
Take joint limits also for a bounded number of uniform deletions
and their subsets in each of these experiments, using a diagonal
subsequence for all fixed numbers. Keep the empirical measures
after deletion, the distances at the distinguished indices, and
the lengths and volumes of the projected deleted lists. At level
one retain $L_J$ and the corresponding $g_i$. All entries can
initially be compactified. A uniform index in $K$ has the empirical
law conditionally on $K$. The same conditional sampling rule holds
in the limit given the limiting empirical measure, by testing
bounded continuous functions first. In particular the conditional
chance of a positive limiting distance is $\Theta_K$.

Here and below the counting rule passes to the limit in the
direction from deletion to extension. In fact the multiplier
$V_F(Y)$ for the reverse of the reweighting in Section~\ref{sec:angles}
has bounded second moment under deletion. Its second moment is
a bounded constant times its first moment under extension, where
the latter is bounded by the projected length identity. Thus the
multiplier is uniformly integrable and the limiting identity of
measures applies also to bounded Borel tests. For one deletion the
multiplier is $r_{K,i}$ and even its third moment is bounded,
since the second moment of the new length under extension is
bounded. In particular there is almost surely no empirical mass at
infinity for $K\sim\PP_h$.

We need finiteness of the projected lengths of \emph{individual}
deleted rows, also when the joint volume tends to zero. At level
one, delete $q$ rows from $J$ to get $F$ and first require
$g_i\le B$ at each deleted index, losing $O_q(B^{-2})$.
Use Lemma~\ref{le:shift} with these bounds. If any of the deleted
rows has projected length exceeding $b$, every direction in its
patch has at least one such long row with absolute offset at most
$c_{q+1}/B$. Under $\PP_{q+1}$ and a uniform direction the chance
is $O_q(1/b)$ by summing the one-site spherical bound
$O_q(1/(m b))$ for $b\ge1$. In dimension two this bound uses only
the spherical density near zero. The cost of transfer is fixed
for fixed $B$. Let $b$ tend to infinity and then $B$ tend to
infinity. This proves tightness. To start at level $h>1$ first
delete $h-1$ indices at level one and use the reverse density
above. Cauchy--Schwarz transfers tightness.

For one deletion $K\to K-i$ we have, almost surely,
\begin{equation}\label{eq:preserve}
       \Theta_{K-i}\ge\Theta_K,\qquad
       \Theta_{K-i}=\Theta_K\quad\text{if }r_{K,i}>0 .
\end{equation}
Here the inequality on $r$ refers to its limiting value. Indeed
sample a second uniform distinct index $j$. We have
\[
 r_{K-i,j}\ge r_{K,j},\qquad
 r_{K,i}r_{K-i,j}=r_{K,j}r_{K-j,i}.
\]
The last factor is finite by the projected length bound, so the
positive-distance indicators coincide if $r_{K,i}>0$. Given
the two empirical measures and $r_{K,i}$ the conditional probability
that $j$ changes from zero to positive distance is
$\Theta_{K-i}-\Theta_K$. To see this, test first with continuous
functions of the two distances separately. The marginal for $j$
in the first measure has error at most twice the supremum norm
of the test divided by $|K|$, and the second is exact. This
establishes the two marginal laws in the limit and hence the
claim. The same monotonicity applies along longer chains under
any of our deletion experiments by the same argument.

For any Borel set $I\subseteq[0,1]$, \eqref{eq:preserve} gives
\begin{equation}\label{eq:population}
       s_{h+1}\nu_{h+1}(I)
         =s_h\E_h\big[\one_{\{\Theta_K\in I\}}r_{K,i}\big].
\end{equation}
Thus $\nu_{h+1}$ is equivalent to the restriction of $\nu_h$ to
$(0,1]$. This proves the first assertion of \eqref{eq:zeroedge}.

\subsection*{Conditioning on a positive lower endpoint}
Suppose the common essential infimum of $\nu_h$, $h\ge2$, is
$u>0$. Take $I=[u/2,u+\xi]$ with $\xi>0$ as small as desired,
avoiding atoms at the upper endpoint. We allow the interval
to extend past one. At level one this choice excludes a possible
atom at zero. Put $p_h=\nu_h(I)>0$. We claim that, uniformly
in $\xi$,
\begin{equation}\label{eq:condp}
        s_h p_h\asymp_{u,h} p_1,\qquad
        \E_1[\one_{\{\Theta_J\in I\}}L_J^l]\le C_{u,l}p_1
                                    \quad(l\ge1).
\end{equation}

For the upper comparison, the counting rule and the mean square
length bound give
\[
 \E_h[\one_{\{\Theta_K\in I\}}r_{K,i}^3]
       \le C_h \E_h[\one_{\{\Theta_K\in I\}}r_{K,i}].
\]
Indeed under extension use the squared length, first truncated,
and at the starting set test membership of $\Theta_{K-i}$ in $I$.
Apply \eqref{eq:preserve} and monotone convergence. H\"older's
inequality and \eqref{eq:population} give the upper comparison.

For the other direction, apply Lemma~\ref{le:angular} only to
planes at level two in the indicated interval. As in the proof of
Lemma~\ref{le:weights}, and using $m\delta_i r_i\ge c'/g_i$,
we get in the limit
\[
 \E_1\!\left[\one_{\{\Theta_J\in I,\ r_{J,i}>0\}}
                    (1+L_J^l)/g_i\right]\le C_l s_2 p_2 .
\]
More explicitly, at finite $m$ use a bounded continuous cutoff of
the empirical measure at level two. Pass first with the integrand
truncated and with continuous cutoffs for $L_J$ and $1/g_i$,
then approximate the indicator at level two and use
\eqref{eq:preserve}. Equivalently the finite inequalities give
domination of the corresponding measures on the space of
empirical measures, which passes to Borel tests in the limit.
Given the level-one empirical measure and $L_J$, the conditional
second moment of $g_i$ is at most $L_J$, by truncation and the
definition of $L_J$. H\"older's inequality therefore bounds the
conditional mean of $\one_{\{r_{J,i}>0\}}/g_i$ from below by
$\Theta_J^{3/2}/\sqrt{L_J}$. On the interval in question
$\Theta_J\ge u$. Using $l$ large enough now proves both the
lower comparison at level two and the moment assertion.

For higher levels the conditional mean of $r_{J,i}$ given
$\Theta_J\in I$ is bounded below, and its conditional third moment
is bounded above. Thus with conditional probability bounded below,
a fixed positive fraction of the indices have distance above a
fixed positive constant. Indeed for a fixed $j$, given $J$, sampling $j$ distinct indices
uniformly differs from drawing independently from the empirical
measure of the distances by at most $j(j-1)/(2|J|)$ in total
variation for the list of initial distances, by coupling until the
first repeat. Thus the limiting initial distances have the independent
empirical law conditional on the limiting measure.
Uniformly deleting $h-1$ such indices has
conditional probability bounded below and gives a projected volume
bounded below. On this event $\Theta$ is unchanged throughout the
deletions. The counting rule gives the remaining lower comparison.
This proves \eqref{eq:condp}.

\section{Restoration and the contradiction}\label{sec:restoration}

We continue the proof of Theorem~\ref{th:theta}. For each fixed
interval $I$ above use finite events $A_h$ at level $h$ converging
jointly to $\{\Theta_K\in I\}$ in the indicated limiting experiments.
For clarity, use
\[
             A_h(K)=\{f_{\tau_m}(K)\in I\},
                   \qquad \tau_m\downarrow0
\]
with the cutoff decreasing sufficiently slowly. One can choose
thresholds avoiding atoms of the expected empirical measures
in all the countably many experiments and then take a diagonal
sequence. This gives joint convergence of the fractions to
$\Theta$. Apply the interval test where its endpoints have
zero mass. In a deletion ending at a set whose law might be
singular with respect to its own level law, we need only the
upper bound by the \emph{closed} interval, or agreement with
the starting test wherever $\Theta$ has been preserved.
The notation $\E_{h,I}$ below means finite expectation given
$A_h$. When a starting set $F$ is followed by a uniform
ordered list $Y$ of distinct exterior indices, the expectation
includes this list.

Fix $k=12$ and $q=k-1$. We use the following consequences.
All constants in these limit superior bounds are independent
of the interval.
\begin{enumerate}
\item For $1\le j\le k-2$,
\begin{equation}\label{eq:conditionalV}
          \limsup_m\E_{k,I}\frac1{V_F(Y)}\le C_k
                                  \qquad(|Y|=j).
\end{equation}
For $j=q$ this holds on $V_F(Y)\ge b$ for every fixed $b>0$,
with the same uniformity also in $b$.
\item For fixed $0<a<A_0$ and $|Y|=2$, writing $\ell_i=\norm{P_Fx_i}$,
\begin{equation}\label{eq:pairrestore}
 \lim_{\delta\downarrow0}\limsup_m
  \E_{k,I}\frac{\one_{\{a\le\ell_i\le A_0\ (i\in Y),\ s_{ij}\le\delta\}}}
                      {V_F(Y)}
              \le C_k\xi,\qquad Y=(i,j).
\end{equation}
\item For $|Y|=q$, $J=F\cup Y$ and $B\ge1$,
\begin{equation}\label{eq:condg}
 \limsup_m\E_{k,I}\frac{
       \one_{\{V_F(Y)\ge b,\ \prod_{i\in Y}(1+g_{J,i})> B\}}}
                        {V_F(Y)}
          \le C_k B^{-2}\qquad (b>0).
\end{equation}
\end{enumerate}

Indeed, applying the counting rule turns each expectation into
a deletion probability from level $k-j$ times a factor asymptotic
to $s_{k-j}/(s_k p_k)$. In \eqref{eq:conditionalV} the starting
$\Theta$ of the deletion cannot exceed the ending $\Theta$.
When $k-j\ge2$ it is already at least $u$, so it must be in $I$.
For $k-j=1$ the positive volume cutoff and finiteness of the
projected lengths imply that all deletions have positive limiting
distances. Thus $\Theta$ is preserved. Use \eqref{eq:condp}.
For \eqref{eq:condg}, in addition use
\[
    \E_1\left[\one_{\{\Theta_J\in I\}}
              \prod_{i\in Y}(1+g_{J,i})^2\right]\le C_k p_1
\]
in the limit. This follows by sampling without replacement
and bounding the conditional product moment by
$C_q(1+L_J)^q$ at finite $m$, then truncating and using
\eqref{eq:condp}. The closed product cutoff $\ge B$ suffices.

For \eqref{eq:pairrestore}, start with $H$ at level $k-2$.
In the limit of the closed tests as $\delta\downarrow0$ both
$r_{H,i}$ and $r_{H,j}$ are zero, since each is its projected
length times $s_{ij}$. But $r_{H-i,j}\ge a$. Also
\[
                u\le\Theta_H\le\Theta_{H-i}\le\Theta_F\le u+\xi .
\]
After deleting $i$, the conditional probability that $j$ changes
from zero to positive distance is $\Theta_{H-i}-\Theta_H$.
We bound this probability on
$\{\Theta_H\in I,\ \Theta_{H-i}\in I\}$, dropping the test on $F$.
The resulting bound is $\xi p_{k-2}$. This proves
\eqref{eq:pairrestore} by \eqref{eq:condp}.

\subsection*{A uniform choice of patches}
We keep $\xi$ fixed in each passage to a limit in $m$.
In particular \eqref{eq:pairrestore} need not give uniform
integrability along any diagonal sequence with $\xi\to0$.

In $E_F$ take $S_0$ to be all sites with
$a\le\ell_i\le A_0$. Choose $a,A_0$ independent of $\xi$ so the
conditional expected size is at least $m/2$ for large $m$,
by \eqref{eq:conditionalV} with one index and the length identity.
Take the random empirical measure of these sites as in Section~5,
with a further subsequential limit $\mu$ for this interval.
The compact space used for the measures and continuous tests
here permits all masses from zero to two.
Then
\[
 \E\mu(K)\ge1/2,\qquad
 \E\int V^{-1}\dd\mu^{\otimes j}\le C\qquad(1\le j\le q).
\]
For $j=q$ the bound away from dependence in
\eqref{eq:conditionalV} alone does not address mass on dependent
tuples. To justify this display at that endpoint, observe that
the \emph{unconditional} bound on the full reciprocal volume
divided by $p_k$ proves finiteness for this fixed interval by
lower semicontinuity. This rules out mass on dependence. Now use
the conditional bound on compact sets away from dependence and
increase them to obtain the uniform estimate.

Use the section measure $\lambda$ in Lemma~\ref{le:sections}.
Its construction is unchanged. Formula \eqref{eq:qmom} holds
as stated for fixed continuous tests away from dependence, since
it used no pair tail bound. In \eqref{eq:single} the right hand
side must be increased by $C\xi$, by \eqref{eq:pairrestore}
when removing the pair cutoff. In particular for continuous
$0\le\phi\le1$ the long count can be estimated with
\begin{equation}\label{eq:L2cost}
 \limsup_m \E|M_R(\phi)-f(\mu_m,y)|^2
       \le \E|\lambda(\phi)-f(\mu,y)|^2+C(1/R+\xi).
\end{equation}
All finite expectations in this argument condition on $A_k(F)$.
The first moment with a continuous weight $f$ has the exact
limit $\E f(\mu,y)\lambda(\phi)$.

We claim that patches as in \eqref{eq:patch} can be chosen
with $d$, their event probability and the separation constants
all bounded below independently of the interval. Here a
one-site count is useful. First, for a sufficiently small fixed
$v>0$, the expected $\mu^{\otimes q}$-mass on $V>2v$ is bounded
below, by Jensen's inequality and the uniform integral bound.
A finite cover by products of patches with closures in $V>v$
supplies one product with a uniform positive expected mass.
More explicitly one may cover $V\ge2v$ with smaller open products
inside those patches and choose bumps equal to one on the
smaller closures. Use the larger patches with disjoint direction
closures and small enough that their directions are uniformly
independent. The cover and all bumps are chosen from a fixed
finite family.

Count ordered $q$-tuples in the smaller patches with absolute
offsets at most $e_0$, for a sufficiently small constant $e_0$.
The expected count has limit inferior at least $c_9 e_0^q$
by the spherical kernel formula on these independent sets
and the open-set lower bound. The cost of dropping tuples with
$\prod_{i\in Y}(1+g_{J,i})>B_0$ is at most $C e_0^q/B_0^2$
in the limit superior by \eqref{eq:condg}. Fix $B_0$ large
and then $e_0$ small. The remaining count is at most $q!$
by the uniqueness argument in Lemma~\ref{le:mass}.
The opportunity to choose $e_0$ after $B_0$ uses that the
lower and upper kernel constants work for every fixed $0<e_0<1$
as $m$ tends to infinity.

For completeness take a further limit in distribution of the
indicator of a remaining tuple jointly with $(\mu_m,y)$, writing
$D$ for the limiting indicator. Thus $\E D\ge c_{10}>0$ uniformly.
For any of the bumps $\phi$ just chosen and every nonnegative
continuous $f$, the indicator is bounded by the single-site
count in that bump, so
\[
              \E[f(\mu,y)D]\le
                  2 e_0\E[f(\mu,y)\lambda(\phi)] .
\]
The inequality extends to Borel indicators by domination of
measures. Consequently the cost on $D=1$ of any one of the $q$
masses being less than $4d$ is at most $8q e_0d$. This proves
the claim. It avoids a uniform integrability requirement for
products of $q$ section masses over the different intervals.

\subsection*{The final comparison}
In each of these limits construct $B_s$ as in
\eqref{eq:close}. The lower bound $c_2s$ is uniform in the
interval, by the claim and the circle partition. The compact
cutoff away from dependent tuples may depend on both $s$ and
the interval. In particular its lower bound on volume need not
be uniform.

Put $B=s^{-3/5}$ and $e=c_3/B$ with $c_3$ sufficiently small.
In the count $Y_s$ of Section~6 keep just the tuples satisfying
\[
                \prod_{i\in Y}(1+g_{J,i})\le B
\]
and denote the resulting count by $Y_s^*$. As before it is at
most $q!$. The loss in expectation has limit superior at most
$C e^q s^{6/5}$ by \eqref{eq:condg}. Choose $s$ sufficiently small,
then choose the interval so that $\xi$ is sufficiently small
compared with $e^q s$. Repeat Lemma~\ref{le:mass} with
\eqref{eq:L2cost}. The approximation error in the continuous
test may be made as small as desired for this fixed interval,
and $R$ may then be made arbitrarily large. The extra loss is
at most $C q!d^{-2}\xi$. We obtain
\[
            \liminf_m\E Y_s^*\one_{\{M_R(\psi)\ge d\}}
                                      \ge c_{11} e^q s .
\]
Here and in what follows the positive lower constants are
independent of $s,\xi$ and the sufficiently large fixed $R$.

In the experiment with $J$ at level one and $q$ uniform
deletions $Y$ yielding $F$, it follows that an event of
probability at least $c_{12}p_k s$ has all of the following
properties. We have $A_k(F)$, the product bound, and a unit
vector $v\in E_F$ with
\[
 \begin{split}
   |\langle x_j,v\rangle|&\le C s^{2/5}|u_j|
                                       \quad(j\notin J),\\
   |\langle x_j,v\rangle|&\ge c_{13},\qquad |u_j|\le 2R
             \quad\text{for at least }2dR\text{ sites in }S_0 .
 \end{split}
\]
Indeed \eqref{eq:far} and \eqref{eq:hole} apply with $r_{J,i}\le A_0s$
and $g_{J,i}\le B$. To pass back to deletion multiply by
the conditioning probability and use the upper kernel bound
$Ce^q/(m^q V_F(Y))$ and the counting rule. There are no further
deletions.

Apply Lemma~\ref{le:shift} with dyadic upper bounds $B_i$ obtained
by rounding each $1+g_{J,i}$ upwards. Their product is at most
$2^q B$ and there are at most $C(1+|\log s|)^q$ choices.
As in Section~7, use a fixed finite net in $E_F$ to detect
$|\langle x_j,v\rangle|\ge c_{13}$ on sites of length at most
$A_0$, at the cost of reducing the threshold by a fixed factor.
For some net member the counts for its fixed weights satisfy
\[
       N_t(y)\le q,\qquad N_{4R}(y)\ge dR,\qquad
                  t=c_{14}s^{-2/5}.
\]
Here $c_{14}$ is small enough, and $R$ may be increased to ensure
$t\le4R$. Use Theorem~\ref{th:counts} with exponent ten,
conditioning on $A_k(F)$. Its proof gives a constant independent
of the interval in the limit superior: the multiplicity terms
use \eqref{eq:conditionalV} through order ten, and errors tending
to zero remain negligible on division by $p_k$ for the fixed
interval. For small $s$ the two counts divided by their radii
differ by at least $d/8$. The transfer and the moment estimate give
\[
       c_{12}p_k s\le C(1+|\log s|)^q s^{-3/5}p_k t^{-5}
                     \le C'(1+|\log s|)^q p_k s^{7/5}.
\]
Cancel $p_k>0$ before taking $s$ to zero. This contradiction proves
\eqref{eq:zeroedge}.

Finally the set of measures assigning mass less than $\eta$
to the closed set $[a,\infty]$ is open in the weak topology.
By \eqref{eq:zeroedge} it has positive probability in every
subsequential limit. Passing to a subsequence realizing the
limit inferior gives the last assertion of
Theorem~\ref{th:theta}.

\section{A moment representation for the reciprocal volumes}
\label{sec:moment}

The distance fraction has a second interpretation. It bounds the
support of a measure representing the limiting reciprocal volumes.
In the subsequence of Section~\ref{sec:theta} put
\[
                b_h=\frac{\pi^{h/2}}{\Gamma(h/2)}s_h .
\]
In particular $b_1=1$. This normalization uses the spherical
constants $c_{h,j}=\Gamma(h/2)/(\pi^{j/2}\Gamma((h-j)/2))$.

\begin{theorem}\label{th:moment}
There is a probability measure $\zeta$ on $[0,1]\times[0,\sqrt{2\pi}]$,
with coordinates $\theta,z$, such that
\begin{equation}\label{eq:mix}
            b_h\nu_h(D)=\int_{\theta\in D}z^{h-1}\dd\zeta
                 \qquad(h\ge1)
\end{equation}
for every Borel set $D\subseteq[0,1]$. It is supported on
$0\le z\le\sqrt{2\pi}\,\theta$. The second marginal has infinitely
many positive support points accumulating at zero. Consequently
for every $n\ge0$ and $l\ge1$ the matrix
\[
                  (b_{l+i+j})_{0\le i,j\le n}
\]
is positive definite.
\end{theorem}

\begin{proof}
For $h\ge3$ choose an independent uniform orthonormal coordinate
system in $E_F$, $F\sim\PP_h$. Take subsequential limits of the
empirical probability measures of the projected exterior rows,
jointly with $\Theta_F$ from Section~\ref{sec:theta}. We forget
row signs and denote these limiting measures by $\mu_h$, using
$(\ell,p)$ for a site. The mean square length bound and the
one-index counting rule ensure that $\mu_h$ is a probability on
positive finite lengths and lines. We may pass to a common
subsequence in all fixed dimensions.

For $j=1,2$ and nonnegative bounded Borel $f$,
\begin{equation}\label{eq:regmom}
 \E_h\left[f(\Theta_F)\int V^{-1}\dd\mu_h^{\otimes j}\right]
       =\frac{s_{h-j}}{s_h}
            \int f(\theta)\theta^j\dd\nu_{h-j}(\theta).
\end{equation}
The integral is finite almost surely by lower semicontinuity,
omitting repeated indices before taking the limit. In particular
two independent sites have distinct directions almost surely.
To check equality, first insert a continuous cutoff on $V$ vanishing
near zero and apply the counting rule. In the limiting deletion
experiment $V>0$ exactly when each of the $j$ original deleted
indices has positive limiting distance before any deletion.
Indeed the projected row lengths are finite, and the distance
to the span of the other projected rows is the original distance.
For two rows the assertion also follows from the sine formula.
When $V>0$ the fraction $\Theta$ is preserved at every step.
The conditional probability of these $j$ positive distances,
given the starting empirical measure, is its positive fraction
to power $j$, by sampling without replacement. Increase the
cutoffs to one on positive volumes. This proves the identity
first for continuous tests and hence for Borel tests.

Let $y$ be an independent uniform unit normal in dimension $h$.
Write $D_h$ for the limit, in mean square over all these choices, of
\[
       \frac1{2t}\int\one_{\{\ell|\langle p,y\rangle|\le t\}}
                          \dd\mu_h(\ell,p),\qquad t\downarrow0.
\]
The two-kernel proof in Lemma~\ref{le:sections} applies here.
The bounds $C_h/V$ hold at all positive finite lengths, so
\eqref{eq:regmom} supplies domination. We obtain
\begin{equation}\label{eq:twom}
 b_h\E_h[f(\Theta_F)D_h^j]
        =b_{h-j}\int f(\theta)\theta^j\dd\nu_{h-j}(\theta)
                           \qquad(j=1,2).
\end{equation}

We next project along a single site. For $h\ge4$ and nonnegative
bounded Borel $g$ we have
\begin{equation}\label{eq:consist}
 b_h\E_h[D_h g(\Theta_F,D_h)]
     =b_{h-1}\E_{h-1}[\Theta_K g(\Theta_K,D_{h-1})] .
\end{equation}
To see this, consider the measure on $(\Theta_F,\mu_h,y)$
with density $D_h$. The one-kernel computation represents it
by integrating a site $(\ell,p)$ against
$c_{h,1}\dd\mu_h/\ell$ and then taking $y$ uniformly in the unit
sphere of $p^\perp$. Project $\mu_h$ orthogonally onto $p^\perp$,
retaining the actual lengths of the new projections. This is
well defined since there are almost surely no parallel sites of
positive mass.

Under the indicated finite measure the joint law of $\Theta_F$
and the projected measure, in fresh uniform coordinates, is exactly
the level $h-1$ law weighted by $(b_{h-1}/b_h)\Theta_K$.
Indeed first cut off the selected length near zero. The operation
is then the limit of choosing a uniform exterior row, weighting
by $c_{h,1}/\ell$ with this cutoff, and adding that row to $F$.
Projection of the empirical measure converges since the limiting
measure gives no mass to the discarded line, and omitting the
selected row costs vanishing mass. Equivalently one may take
continuous tests of vectors up to sign, allowing zero during
projection, and independently rotate the output coordinates.
The counting rule changes the experiment to a uniform deletion
at level $h-1$. Removing the cutoff \emph{after} taking the limit
keeps just the positive-distance deletions and hence gives the
factor $\Theta_K$, with $\Theta$ unchanged. This proves the
asserted law, including the independent uniform normal within
the projected space.

For every positive width the scalar slab integral is unchanged
by this projection, since $y\perp p$. Its convergence in probability
before projection also holds after weighting by $D_h$, by absolute
continuity. After projection use convergence at level $h-1$ with
its bounded weight. The two limits therefore agree in the
joint experiment, proving \eqref{eq:consist}.

Taking $g$ supported on a zero second argument in
\eqref{eq:consist} gives $D_h>0$ almost surely at every $h\ge3$,
by \eqref{eq:zeroedge} at that level. Thus the joint level laws
of $(\Theta_F,D_h)$ multiplied by $b_h$ are obtained successively
from the level-three law multiplied by $b_3$ by weighting at each
step by $\Theta_F/D_h$. Define $\zeta$ on $\theta>0$ by taking
the law at level three, weighting by $b_3 D_3^2/\Theta_F^2$, and
using coordinates
\[
                         (\theta,z)=(\Theta_F,\Theta_F/D_3).
\]
By \eqref{eq:twom} its first marginal is $\nu_1$ restricted to
positive values, and its first $z$-moment as a measure in $\theta$
is $b_2\nu_2$. These statements follow by truncation when dividing
by $\Theta_F$. Add the mass $\nu_1(\{0\})$ at $(0,0)$. Iterating
\eqref{eq:consist} proves \eqref{eq:mix} for all $h$.

It remains to bound the support. Conditionally on $\Theta_K=\theta$
at level $h$, a uniform distance $r$ has probability $\theta$
to be positive. The length identity in the extension experiment
gives $\E[r^3\mid\theta]\le(h+1)\E[r\mid\theta]$, as in
\eqref{eq:condp}. Hence $\E[r\mid\theta]\le\theta\sqrt{h+1}$.
By \eqref{eq:population},
\[
             b_{h+1}\dd\nu_{h+1}(\theta)
          \le \frac{\sqrt{h+1}}{c_{h+1,1}}\,
                          \theta\, b_h\dd\nu_h(\theta).
\]
The coefficient tends to $\sqrt{2\pi}$ by Stirling's formula.
Iteration bounds the $n$th moment of $z/\theta$ on $\theta>0$
by the product of the first $n$ coefficients. Taking $n$th
roots proves the support bound.

By \eqref{eq:zeroedge}, for each $\eta>0$ the integral of $z$
over $0<\theta<\eta$ is positive. The support bound now supplies
positive $z$ arbitrarily close to zero. Finally the quadratic
form of the displayed matrix in the theorem integrates
$z^{l-1}$ times the square of a polynomial. No nonzero polynomial
of fixed degree vanishes at all those positive points.
\end{proof}

\begin{corollary}\label{cor:finite}
For a finite array put
\[
   b_{h,m}=\frac{\pi^{h/2}S_h}{\Gamma(h/2) S_1}
                  \qquad(1\le h\le m).
\]
Fix $n\ge0$, $l\ge1$ and $c>0$. For all sufficiently large $m$
every array satisfying \eqref{eq:hyp} has
\[
  \lambda_{\min}\big((b_{l+i+j,m})_{0\le i,j\le n}\big)
                                \ge d(c,l,n)>0 .
\]
In particular a Parseval sequence for which the limit superior
of this least eigenvalue is nonpositive for any fixed $l,n$
must have $\omega=o(m^{-2})$.
\end{corollary}
\begin{proof}
Otherwise pass to a subsequence on which the least eigenvalues
have limit superior at most zero. The compactness argument of
Section~\ref{sec:theta}, Theorem~\ref{th:moment} and continuity
give a strictly positive limit on a further subsequence.
For the last assertion apply this argument if necessary on a
subsequence satisfying \eqref{eq:hyp}.
\end{proof}

There is also a pointwise consequence for the limiting section
density in the proof. At level three, the support inequality
$z\le\sqrt{2\pi}\,\theta$ and the strictly positive change of
density give $D_3\ge1/\sqrt{2\pi}$ almost surely.
By \eqref{eq:consist} the same holds at every fixed level $h\ge3$.
These are limits of sections of the limiting measures. They need
not describe the number of sites in a slab of fixed microscopic
width for a single finite array.

\subsection*{Two-step tests and a random comparison}

One simple test uses no transcendental constants in its inputs.
For $1\le h\le m-2$ put
\[
               R_{h,m}=\frac{S_{h+2}}{h S_h}
                      =\frac{b_{h+2,m}}{2\pi b_{h,m}}.
\]
For each fixed $h$, under \eqref{eq:hyp} the three quantities
$R_{h,m}$, $R_{h+1,m}-R_{h,m}$ and $1-R_{h+1,m}$ all have
strictly positive limit inferior. Indeed in any subsequential
representation $R_{h,m}$ tends to the mean of $z^2/(2\pi)$
under the probability measure proportional to $z^{h-1}\dd\zeta$.
This mean lies strictly between zero and one. Tilting again by
$z$ strictly increases the mean, since $z$ and $z^2$ have strictly
positive covariance for a nonconstant nonnegative variable.
Pass to subsequences as in Corollary~\ref{cor:finite}.
Thus, for example, $\limsup_m(R_{2,m}-R_{1,m})\le0$
would give $\omega=o(m^{-2})$ for a Parseval sequence.

For comparison let the column space of $A$ be uniform on the
real Grassmannian and its columns orthonormal. Then
\[
      \frac{\E S_{h+2}}{h\,\E S_h}=\frac{m}{m-1+h}.
\]
To verify this, project off $i$ fixed rows. In the remaining
$n-i$ coordinates the projected column space is the intersection
of the original space with the corresponding coordinate subspace,
of dimension $m-i$ almost surely. It is uniform by orthogonal
invariance, even conditionally on the Gram matrix of the removed
rows. The next squared row length before multiplication by $m$
has beta law with parameters $(m-i)/2$ and $(n-m)/2$, by the
spherical coordinate formula. Taking successive inverse square
root moments gives
\[
 \E S_h=m^{-(m-h)/2}
       \frac{\Gamma(h/2)\Gamma(n/2)}
            {\Gamma(m/2)\Gamma((n-m+h)/2)} ,
\]
which yields the ratio. This is a ratio of expectations.
The deterministic test uses volumes from one array at each size.

The ancillary programs evaluate $R_{h,m}$ and the distribution
of $f_a$ using integer comparisons and outward rounding for
arrays specified by integer directions and then whitened.
For the three examples at $m=4,6,8$, respectively, $R_{1,m}$
rounds to $1.69735,1.72514,1.68360$ and $R_{2,m}$ to
$1.05088,1.17010,1.23645$. The asymptotic inequalities come
with no effective dimension threshold. These finite values
therefore give no contradiction.

\section{The remaining obstruction}

There is an elementary reason that the bounded expectation in
\eqref{eq:three} alone cannot give the uniform integrability used
in Section~5. For a square integer $N$, take $\sqrt N$ centers
in a bounded affine chart, on a regular grid of spacing comparable
to $N^{-1/4}$. About each put a grid of $\sqrt N$ sites in a disk
of radius $N^{-1/2}$, with spacing comparable to $N^{-3/4}$.
For simplicity take $N$ a fourth power. Perturb the sites by less
than a small fixed fraction of the spacing to put them in general
position. The sum of inverse distances between distinct disks
is $O(N^2)$ by the annular estimate on the centers. The sum
within one disk is $O(N^{3/2})$ by the same estimate after
rescaling. Thus the total divided by $N^2$ is bounded. But in
any subset of size at least $\eta N$ there are at least
$\eta^2 N^{3/2}-N$ ordered distinct pairs in common disks,
by Cauchy--Schwarz. Their distances are $O(N^{-1/2})$.
This gives the divergence in Theorem~\ref{th:main} on these
abstract point sets in dimension three for every such $b$.

These grids have no prescribed compatibility between different
projections of one array. Theorems~\ref{th:theta} and
\ref{th:moment} impose restrictions across dimensions. One
possible next step would be to prove that, for some fixed $h$,
the fraction in Theorem~\ref{th:theta} must be bounded away from
zero almost surely by a positive constant under \eqref{eq:hyp}.
A different approach would be to rule out the strict growth of
the two-step ratios for all fixed $h$. Either route would exclude
the inverse-square order. The question of exponential decay for
arbitrary real arrays would remain.

\end{document}